\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\author{Ranbaixin}
\date{}
\title{Individual and Uniform Bounds for Signed Prefix Minima}
\begin{document}\maketitle
\begin{abstract}
We characterize when the least absolute signed sum of every prefix is bounded by a given constant. A growth condition from MathOverflow implies such a bound for each sequence, but no uniform eventual bound, even for strictly increasing sequences satisfying the original lattice condition. An explicit family attains any prescribed positive minimum at every third prefix. Lean formalizations accompany the proofs.
\end{abstract}
\section{The question}
For nonnegative integers \(a_i\), let \(P_n=\sum_{i=1}^n a_i\), \(P_0=0\), and write
\[
 M_n=\min_{\varepsilon_i\in\{-1,1\}}\left|\sum_{i=1}^n\varepsilon_i a_i\right|,\quad M_0=0.
\]
Signs are chosen afresh for each length. John C \cite{MO} asked whether \(M_n\le1\) eventually for positive integer terms, assuming
\[
 \limsup_{n\to\infty}a_{n+1}/P_n<1,\qquad
 \sum_{i\ge1}\operatorname{dist}(a_i,\lambda\mathbb Z)=\infty
 \quad \text{for every real }\lambda>1.
 \tag{1}
\]
An earlier registered Lean counterexample \cite{old} starts at 2 and appends triples \((x_j,x_j+1,2x_j+1)\) with \(x_0=3\), \(x_{j+1}=3x_j+4\). The following construction uses a different recurrence and rules out every proposed common constant.
\begin{theorem}\label{family}
For each integer \(K>0\) there is a strictly increasing sequence of positive integers satisfying (1), with growth-ratio upper limit \(1/2\), such that \(M_{1+3j}=K\) for all \(j\ge0\).
\end{theorem}
\begin{proof}
Start at \(a_1=K\) and append the triples \((x_j,x_j+1,2x_j+1)\), where \(x_0=K+1\) and \(x_{j+1}=3x_j+2\). Strict increase follows from \(K<x_0\) and \(2x_j+1<x_{j+1}\). Let \(S_j=P_{1+3j}\), the sum before triple \(j\). The recurrences give
\[
 x_j+1=(K+2)3^j,\qquad 2x_j-S_j=K+2+2j.
\]
The possible magnitudes contributed by a signed triple are \(0,2x_j,2x_j+2,4x_j+2\). If a completed triple contributes nonzero, take the last such triple, say with index \(i\). The total has magnitude at least \(2x_i-S_i>K\), because all earlier terms have unsigned sum \(S_i\). Otherwise only the initial term contributes. Choosing \(+,+,-\) on every triple gives magnitude exactly \(K\).

For fixed \(\lambda>1\), the distances of \(x_j\) and \(x_j+1\) to \(\lambda\mathbb Z\) add to at least \(\operatorname{dist}(1,\lambda\mathbb Z)>0\) by the triangle inequality applied to their difference. The disjoint pairs give divergence. Also \(S_j/x_j\to2\), so the ratios at the three positions of a triple tend respectively to \(1/2,1/3,1/2\).
\end{proof}
Taking an integer \(K>C\) defeats any proposed common eventual bound \(C\), even if the cutoff length may depend on the sequence.
\section{The exact bound for one sequence}
\begin{theorem}\label{criterion}
For nonnegative integer terms in any order and an integer \(C\ge0\), one has
\[
 (\forall n\ge0,\ M_n\le C)\quad\Longleftrightarrow\quad
 (\forall n\ge0,\ a_{n+1}\le P_n+C).
\]
\end{theorem}
\begin{proof}
Necessity follows since \(M_{n+1}\ge a_{n+1}-P_n\). For sufficiency, inductively approximate each integer \(t\in[-P_n,P_n]\) within \(C\) by a signed sum of the first \(n\) terms. The empty prefix starts the induction. For the next term \(x=a_{n+1}\), symmetry reduces the task to \(0\le t\le P_n+x\). If \(t-x\ge-P_n\), approximate \(t-x\) by induction and append \(+x\). Otherwise \(x-P_n>t\), and the signed sum \(x-P_n\) differs from \(t\) by at most \(C\), since \(x-P_n\le C\). Taking \(t=0\) now gives \(M_n\le C\) for every \(n\).
\end{proof}
If \(a_1>0\) and the ratio upper limit is below 1, then \(a_{n+1}\le P_n\) eventually. The least all-prefix bound is the maximum of zero and the positive excesses \(a_{n+1}-P_n\); there are only finitely many such excesses. No lattice condition is needed for this individual conclusion. For nondecreasing positive terms and \(C\ge1\), sufficiency also follows from Bruno and O'Shea \cite[Theorem 1 of the journal version; Theorem 2.1 of arXiv v2]{BO} with \(r=1,e=C-1\): the subset sums have gaps at most \(C\), so a subset sum is within \(C/2\) of the midpoint. The direct proof covers arbitrary order and \(C=0\).
\section*{Formalization and AI disclosure}
In the \href{https://github.com/Ranbaixin/mo-515847-lean/tree/bb4f6a633b424741611e04fb8fbbcf4434a3a315}{pinned Lean project}, namespace \texttt{MO515847Extensions}, the main declarations are
\texttt{FixedK.source\_fixed\_K}, \texttt{FixedK.no\_uniform\_final\_bound}, \texttt{signedMinimum\_all\_le\_iff}, and \texttt{source\_signedMinimum\_bounded}. The supporting approximation and finite-limsup results are also formalized. The Palomar entry below covers only the earlier counterexample. The extensions are linked separately; we make no priority claim.

OpenAI Codex assisted with the mathematical development, Lean implementation, checking and exposition. Daily knowledge, an AI assistant, suggested varying the first term of the earlier triple construction. An OpenAI assistant helped prepare this manuscript from the pinned sources.

\end{document}